\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Large finite irreducible matrix semigroups with two generators},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbb Q}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\card}[1]{\lvert #1\rvert}
\begin{document}
\begin{center}
{\fontsize{18}{21}\selectfont Large finite irreducible matrix semigroups\\with two generators\par}
\vspace{9pt}
{\large Robert Barritz\par}
{\small Prepared with substantive AI assistance\par}
\vspace{6pt}
{\small Preprint \(\cdot\) Version 1 \(\cdot\) 29 October 2026\par}
\end{center}
\begin{abstract}
For every \(m\geq1\), we construct two zero-one matrices of order \(20m\)
whose semigroup under ordinary multiplication is finite, consists of
zero-one matrices, is irreducible over \(\Q\), and has at least
\(\binom{2m}{m}^{m}\) elements. One generator is idempotent and the other
has nilpotency index five. Thus \(M_2(n)\), the largest cardinality of a
finite irreducible semigroup of rational \(n\times n\) matrices generated
by at most two matrices, satisfies
\(\limsup_{n\to\infty}n^{-2}\log M_2(n)\geq(\log2)/200\). The construction combines
independently writable balanced subsets, a matrix-unit irreducibility
argument, and a five-layer encoding.
\end{abstract}
\noindent\textbf{Assurance status.}
The results have candidate status under AIM-R v2.6 Accepted~\cite{aimr};
the established-status threshold has not been met. The evidence consists
of the general proofs below, adversarial AI review, and finite diagnostics. No qualified human technical examination or formal
all-parameter verification is recorded.

\section{The question and the construction}

Let \(M_2(n)\) be the largest cardinality of a finite semigroup of rational
\(n\times n\) matrices generated by at most two matrices and irreducible
over \(\Q\). Here irreducibility means that the only common invariant
\(\Q\)-linear subspaces are \(0\) and \(\Q^n\).
Products act on columns from the left, so \(XY\) means first \(Y\),
then \(X\). Words are nonempty; zero and identity are not adjoined for
free. All logarithms are natural. The unrestricted upper bound of
Kiefer--Ryzhikov~\cite{kr2026} ensures that \(M_2(n)\) is finite.

\begin{theorem}\label{thm:main}
For each integer \(m\geq1\), there are zero-one matrices \(A,B\) of order
\(20m\) such that
\[
 A^2=A,\qquad B^5=0,\qquad B^4\ne0,
\]
and \(S_m=\gen{A,B}\) is finite, consists entirely of zero-one matrices
under ordinary integer multiplication, is irreducible over \(\Q\), and
satisfies
\[
 \card{S_m}\geq\binom{2m}{m}^{m}.
\]
Consequently,
\[
 \limsup_{n\to\infty}\frac{\log M_2(n)}{n^2}
 \ \geq\ \frac{\log2}{200}>0.
\]
\end{theorem}

For comparison, Kiefer--Ryzhikov~\cite{kr2026} give the unrestricted
lower size \(3^{\lfloor n^2/4\rfloor}\) and upper size \(3^{n^2}\).
Our fixed-two coefficient \((\log2)/200\) is not claimed sharp.

The dependence on the number of generators matters here.
Kiefer--Ryzhikov~\cite[\S2, \S8 and \S9]{kr2026} give large finite irreducible
examples without a fixed generator bound and discuss dependence on
generators. The precise \(M_2\) formulation above is our formulation,
rather than a quoted conjecture from that paper. Their block construction
is a starting point for ours.

The main mechanism has three steps. In dimension \(4m\), three matrices
write an arbitrary \(m\)-subset of \(2m\) positions into each of \(m\)
separate pairs. Each write erases the old contents of its pair, preventing
integer multiplicities. A fourth generator, a single matrix unit, makes
the representation irreducible without losing finite zero-one closure.
A reset and a truncated shift then encode these four matrices in five
layers. This last step is a degree-controlled version of the classical
finite two-generator embedding method; the idempotent/nilpotent
signature itself is already present in Higgins~\cite[Theorem~1.1]{higgins}.

Our originality assessment is provisional. Kim--Roush's
\emph{Two-generator semigroups of binary relations}~\cite{kr1978} is a
particularly relevant older source. Its publisher abstract and the
explicit later construction in Fleischer--Kufleitner~\cite[Theorem~4.2]{fk}
have been inspected, but the full 1978 article has not been obtained or
read. We therefore make no categorical priority claim. The candidate
contribution is the combination of a constant-generator family,
controlled rational representation degree, and irreducibility giving the
fixed-two quadratic scale. The coefficient \(1/200\) is secondary.

\section{A four-generator semigroup}

We first recall a finite class from the construction in
Kiefer--Ryzhikov~\cite[\S8.1]{kr2026}, giving the closure argument
explicitly. Partition a coordinate basis into nonempty blocks \(B_i\).
For each output block \(i\), choose one input block \(B_{\sigma(i)}\) and
a function \(f_i:B_{\sigma(i)}\to B_i\). For \(a\in B_i\), define
\(X_{a b}=1\) precisely when \(b\in B_{\sigma(i)}\) and
\(a=f_i(b)\), and set \(X_{a b}=0\) otherwise. Call such a matrix
\emph{block-functional}.
A column may have nonzero entries in several output blocks.

\begin{lemma}\label{lem:closure}
For a fixed block partition, the block-functional matrices form a finite
multiplicatively closed class of zero-one matrices under ordinary
multiplication.
\end{lemma}
\begin{proof}
If \(X\) uses \((\sigma,f)\) and \(Y\) uses \((\tau,g)\), output block \(i\)
of \(XY\) selects input block \(\tau(\sigma(i))\) and the function
\(f_i\circ g_{\sigma(i)}\). For each source column and output coordinate
there is at most one contributing intermediate coordinate: within the
selected intermediate block, \(Y\) is a function. Thus no sum exceeds one.
There are only finitely many choices.
\end{proof}

Put \(d=4m\), and take the basis
\[
 u_1,\ldots,u_{2m},\quad w_{10},w_{11},\ldots,w_{m0},w_{m1}.
\]
The blocks are \(U=\{u_1,\ldots,u_{2m}\}\) and
\(W_i=\{w_{i0},w_{i1}\}\).
Let
\[
 p=(u_1\,\cdots\,u_{2m}),\quad q=(u_1\,u_2),\quad
 c=(w_{10}\,w_{20}\,\cdots\,w_{m0}\,w_{11}\,\cdots\,w_{m1}).
\]
The cycle \(c\) permutes the pairs as blocks and exchanges their two
labels on wrapping. Define \(P\) to act as \(p\) on \(U\) and identically
on the pairs, and \(D\) to act as \(q\) on \(U\) and as \(c\) on the pairs.
Define \(H\) by
\[
 Hu_j=\begin{cases}u_j+w_{10}&j\leq m,\\
                    u_j+w_{11}&j>m,\end{cases}
 \qquad Hw_{10}=Hw_{11}=0,
\]
and let \(H\) fix the remaining pair coordinates. Then \(P,D,H\) are
block-functional, so \(T=\gen{P,D,H}\) is finite and zero-one. Since
\(P^{2m}=I_d\), it contains the ambient identity.

\begin{lemma}\label{lem:perms}
The group \(\gen{P,D}\) contains every permutation of \(U\) fixing all
pair coordinates, and contains \(c\) fixing \(U\).
\end{lemma}
\begin{proof}
For \(m=1\), \(P\) is the transposition on \(U\), and \(PD\) is the cycle
on the pair. For \(m\geq2\), set \(N=2m\). The commutator
\(P^{-1}DPD^{-1}\) fixes the pairs and acts on \(U\) as
\[
 p^{-1}qpq=(u_N\,u_1\,u_2).
\]
Its \(P\)-conjugates include the non-wrapping adjacent three-cycles
\((i\,i+1\,i+2)\), \(1\leq i\leq N-2\). These generate the alternating
group \(A_N\), as the following induction on this family shows. It is immediate for \(N=3\). For \(N=4\), the
product \((123)(234)=(12)(34)\), its conjugates under \((123)\), and
\((123)\) generate the twelve elements of \(A_4\). For \(N\geq5\),
\(A_{N-1}\) is transitive on ordered pairs of distinct points: any
permutation carrying a pair to another can have its parity corrected
by exchanging two remaining points. Conjugating \((N-2\,N-1\,N)\)
therefore gives every \((i\,j\,N)\); together with the three-cycles on
the first \(N-1\) points these generate \(A_N\).
Since \(p\) is odd for even \(N\), we obtain \(S_N\) acting only on \(U\).
In particular the pure \(q\) is available, and its product with \(D\)
gives the pure \(c\). All inverse notation denotes positive powers of
finite-order permutations, hence genuine words.
\end{proof}

Let \(J_0=\{1,\ldots,m\}\). For an \(m\)-subset
\(J\subseteq\{1,\ldots,2m\}\), choose a pure permutation \(\pi\) with
\(\pi(J)=J_0\), and put
\[
 H_J=\pi^{-1}H\pi,\qquad
 H_{i,J}=c^{i-1}H_Jc^{-(i-1)}\quad(1\leq i\leq m).
\]
The latter matrix fixes \(U\) in its \(U\)-component, sends \(u_j\) also
to \(w_{i0}\) when \(j\in J\) and to \(w_{i1}\) otherwise, annihilates
inputs from \(W_i\), and fixes the other pairs. The indicated powers of
\(c\) carry pair~1 to pair \(i\) without exchanging its labels.
These are all elements of \(T\).

Writes to distinct pairs commute. For any tuple \((J_1,\ldots,J_m)\),
their product sends each \(u_j\) to \(u_j\) plus one coordinate in each
pair, selected by membership in \(J_i\), and annihilates every pair
input. Its pair rows and \(U\)-columns recover the tuple. Hence
\begin{equation}\label{eq:count}
 \card{T}\geq\binom{2m}{m}^{m}.
\end{equation}

For a representative example, take \(m=2\), \(J_1=\{1,3\}\),
\(J_2=\{2,3\}\), and \(X=H_{1,J_1}H_{2,J_2}\). Then
\[
 \begin{aligned}
 Xu_1&=u_1+w_{10}+w_{21},&
 Xu_2&=u_2+w_{11}+w_{20},\\
 Xu_3&=u_3+w_{10}+w_{20},&
 Xu_4&=u_4+w_{11}+w_{21},
 \end{aligned}
 \qquad XW_1=XW_2=0.
\]
Here \(XW_i=0\) means that both basis vectors in the pair are killed.
Applying a second write to pair~1 replaces its recorded subset: its
old pair~1 contribution is annihilated before a new one is added.
Keeping that old contribution would produce coefficients two. This
erasure is the reason ordinary, rather than Boolean, multiplication
stays zero-one.

We now add the matrix unit \(R=u_1w_{10}^{T}\).
The following observation supplies irreducibility.

\begin{lemma}\label{lem:bridge}
Let \(T\) be a finite zero-one matrix semigroup, and let \(u,v\) be
coordinate vectors. Then \(\gen{T,uv^T}\) is finite and zero-one.
If
\[
 \Span_{\Q}(Tu)=\Q^d,\qquad
 \Span_{\Q}(v^TT)=(\Q^d)^*,
\]
it is irreducible over \(\Q\).
\end{lemma}
\begin{proof}
Write \(R=uv^T\) and \(T^+=T\cup\{I_d\}\). For \(Y\in T^+\),
\[
 RYR=(v^TYu)R\in\{0,R\}.
\]
Consequently a word containing \(R\) is zero or \(XRY\), with
\(X,Y\in T^+\). The outer product \((Xu)(v^TY)\) is zero-one and has
only finitely many possible values. The identity here permits absent
endpoint factors; it is not an extra generator.

For a nonzero invariant subspace \(W\), choose \(0\ne z\in W\).
The row spanning condition gives \(Y\in T\) with \(v^TYz\ne0\).
Thus \(RYz\) is a nonzero multiple of \(u\), so \(u\in W\).
The column spanning condition then gives \(W=\Q^d\).
\end{proof}

For our \(T\), the identity and all pure permutation powers from
Lemma~\ref{lem:perms} lie in \(T\). Pure permutations therefore give all \(u_j\) in
\(\Span_{\Q}(Tu_1)\); the vector \(Hu_1-u_1=w_{10}\) and the cycle \(c\)
supply the remaining coordinates. The row orbit of \(w_{10}^T\) under
\(c\) contains every pair-coordinate row. Rows \(w_{10}^TH\pi\) supply
all indicators of \(m\)-subsets of the \(2m\) coordinates of \(U\).
These indicators span \(\Q^{2m}\): for \(j\ne k\), choose an
\((m-1)\)-subset \(K\) avoiding both. The indicators of
\(K\cup\{j\}\) and \(K\cup\{k\}\) differ by \(e_j^T-e_k^T\).
Such differences span the coordinate-sum-zero hyperplane, and any one
indicator has nonzero sum \(m\). This also covers \(m=1\), with
\(K=\varnothing\).

Lemma~\ref{lem:bridge} therefore shows that
\[
 S=\gen{P,D,H,R}
\]
is finite, zero-one, and irreducible in dimension \(4m\), with cardinality
at least~\eqref{eq:count}.

\section{Five layers and two generators}

We isolate the dimension-controlled encoding, including the hypotheses
that allow one fewer layer.

\begin{lemma}\label{lem:encode}
Let \(S=\gen{G_1,\ldots,G_k}\) be a finite semigroup of rational
\(d\times d\) matrices, with \(G_k\) invertible. There are two matrices
\(A,B\) of order \((k+1)d\) generating a finite semigroup containing
a copy of \(S\), with \(A^2=A\), \(B^{k+1}=0\).
If \(S\) is zero-one, so is every encoded product. If \(S\) is
irreducible over \(\Q\), the encoded semigroup is also irreducible.
\end{lemma}
\begin{proof}
Finiteness and invertibility give \(G_k^q=I_d\) for some \(q\geq1\);
in particular \(I_d\in S\).
Use layers \(0,\ldots,k\), each a copy of \(\Q^d\), and set
\[
 C_0=I_d,\quad C_i=G_i\ (1\leq i\leq k),\qquad
 A=\begin{pmatrix}C_0&C_1&\cdots&C_k\\
                  0&0&\cdots&0\\[-2pt]
                  \vdots&\vdots&&\vdots\\
                  0&0&\cdots&0\end{pmatrix}.
\]
Let \(B\) carry layer \(j\) identically to layer \(j+1\), killing layer
\(k\). Directly, \(A^2=A\) and \(B^{k+1}=0\).
Write \(J(s)\) for the block matrix with \(s\) in block \((0,0)\) and
zeros elsewhere. We have
\begin{equation}\label{eq:corners}
 AB^k=J(G_k),\qquad E=(AB^k)^q=J(I_d),\qquad
 EAB^iE=J(G_i)\quad(1\leq i\leq k).
\end{equation}
These are nonempty words. Since \(J(s)J(t)=J(st)\), the corner
\(J(S)\) is contained in \(\gen{A,B}\), faithfully preserving cardinality.

For finiteness observe that, for \(0\leq t\leq k\),
\(AB^tA=J(C_t)A\). Thus every word containing \(A\) is zero or has form
\begin{equation}\label{eq:normal}
 B^rJ(s)AB^t,\qquad 0\leq r,t\leq k,\quad s\in S.
\end{equation}
This follows by collapsing each pair of consecutive resets; a word with
a single reset uses \(s=I_d\). Pure powers of \(B\) add only finitely many
possibilities. The form~\eqref{eq:normal} has at most one nonzero block
row. In block column \(j\), its possibly nonzero block is \(sC_{j+t}\)
when \(j+t\leq k\), and zero otherwise. These products belong to \(S\).
So if \(S\) is zero-one, no coefficient exceeds one: distinct block
paths are never added.

Finally, let \(0\ne W\) be invariant under \(A,B\), and choose
\(0\ne z=(z_0,\ldots,z_k)\in W\).
Let \(j\) be the least index with \(z_j\ne0\).
Then \(B^{k-j}z\) has only its last layer nonzero, equal to \(z_j\).
Applying \(A\) gives \(G_kz_j\ne0\) in layer~0. By~\eqref{eq:corners},
\(W\) intersected with layer~0 is invariant under a copy of \(S\).
Base irreducibility gives all of layer~0 in \(W\), and powers of \(B\)
supply every layer.
\end{proof}

Apply the lemma to
\[
 (G_1,G_2,G_3,G_4)=(D,H,R,P),\qquad d=4m,\quad q=2m.
\]
Explicitly the only nonzero block row of \(A\) is
\[
 [\,I_{4m}\ \ D\ \ H\ \ R\ \ P\,],
\]
and \(B\) is the five-layer forward shift. This specifies the promised
matrices of order \(20m\); \(B^4\ne0\).
The irreducible base and~\eqref{eq:count} prove the main construction.
Finally the largest binomial coefficient is at least the average, so
\[
 \binom{2m}{m}\geq\frac{2^{2m}}{2m+1},\qquad
 \frac{\log\card{S_m}}{(20m)^2}
 \geq\frac{\log2}{200}-\frac{\log(2m+1)}{400m}.
\]
Taking the subsequence \(n=20m\) proves Theorem~\ref{thm:main}.

\section{Scope, further extensions, and assurance}
\subsection*{Scope and further directions}

The theorem concerns ordinary multiplication over the integers, viewed
over \(\Q\), with generated zero allowed and no identity freely
adjoined. It supplies an unbounded sequence of dimensions. It gives
neither a sharp constant nor a lower bound in every dimension; the
generators' idempotence and nilpotence do not imply aperiodicity of their
semigroup. Improving the dimension cost and determining the growth of
\(M_2(n)\) beyond this subsequence are separate questions.

The Boolean comparison needs care. The later explicit reproof
in~\cite[Theorem~4.2]{fk} attributes its construction to
Kim--Roush~\cite[Proposition~6]{kr1978}. Its Boolean generator of the form
\(I+F\), with \(F\ne0\) and \(F^2=0\), has ordinary powers \(I+tF\),
so the same matrices are not an ordinary finite example.
There is also a degree obstruction to faithfully representing that
whole Boolean construction over \(\Q\). For their automaton on \(2r+1\)
states, with \(r\geq1\), the subset-relation family, in our column convention, is
\[
 Q_X=I+\sum_{(i,j)\in X} E_{r+j,i},
 \qquad X\subseteq\{1,\ldots,r\}^2,
\]
where \(E_{a,b}\) has its single nonzero entry in row \(a\), column \(b\).
Under Boolean multiplication \(Q_XQ_Y=Q_{X\cup Y}\), so there are
\(2^{r^2}\) commuting idempotents. In contrast, \(d\times d\)
commuting rational idempotents are simultaneously diagonalizable and
number at most \(2^d\). The latter fact follows by successively splitting
into the invariant zero and one eigenspaces of each idempotent.
A faithful representation therefore requires \(d\geq r^2\).
These observations concern that displayed family. They do not settle
what else is in the unread 1978 paper, or exclude other constructions
or quotients. The full-source gap remains open.

\subsection*{Research standard, status and verification}
The proof is the general argument in Lemmas~\ref{lem:closure}--\ref{lem:encode}
and the subset count; no computation is a premise of the theorem.
Finite diagnostics enumerate the complete encoded semigroups at
\(m=1,2\), obtaining respectively \(804\) and \(61\,804\) elements and
checking every generator-extension edge. Two implementations reproduce
these values and the projection identities. Further base-family
diagnostics cover all \(8\,000\) subset tuples at \(m=3\) and \(100\)
fixed-seed tuples at \(m=4\), rather than complete larger semigroups.
The support distinguishes exact integer checks, modular rank
diagnostics, proof review, and file-integrity tests. The universal
arguments have not been formally verified; finite orbit-rank diagnostics
and successful replays alone do not establish irreducibility for arbitrary
\(m\).

\subsection*{AI assistance and actual human assessment}
OpenAI Codex assisted substantively with construction, proof development,
literature assessment, programming, and exposition. A separate ChatGPT
review examined the preceding proof components and supplied the
five-layer refinement. Claude (Anthropic) provided adversarial AI review
of the manuscript; the report records both reviews and their scope.
Robert Barritz directed the target and scope, commissioned checks and
review, and retains responsibility for release and corrections.
No qualified human technical examination is recorded.
The results consequently remain candidates under AIM-R v2.6~\cite{aimr}.

\subsection*{Tools, reproducibility and supporting material}
The accompanying archive
\texttt{two-generator-matrix-semigroups-support-v1.zip}, version~1
(29 October 2026), contains the source and the
\emph{Verification and Reproducibility Report}, version~1, at
\texttt{assurance/VERIFICATION\_AND\_REPRODUCIBILITY.md}.
Its entry guide \texttt{README.md} gives the integrity and finite-replay
commands. The checkers use Python~3 and exact integer arithmetic, with
explicitly labelled modular diagnostics; the report specifies the
tested environment, costs, dependencies, claim coverage, review history,
and limitations. This record supplements the reader-facing proof and
does not certify it.

\subsection*{Reuse and corrections}
Original author-controlled material is offered under CC0~1.0, subject
to third-party rights identified in the support. Correction reports may
be submitted at \url{https://tally.so/r/XxVr7O}, identifying the statement
and edition. Released editions will be preserved, with substantive
corrections linked to the versions they affect.

\end{document}